\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=155mm,textheight=239mm,centering,headheight=14pt,headsep=12pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[expansion=false]{microtype}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,enumitem,xcolor}
\usepackage[unicode,colorlinks=true,linktoc=all,linkcolor=red!75!black,citecolor=blue,urlcolor=blue,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}
\numberwithin{equation}{section}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\title[Cluster algebras without strongly positive bases]{Cluster algebras without strongly positive bases}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\textcolor{blue}{tangqy24@mails.tsinghua.edu.cn}}}
\date{December 26, 2026}
\subjclass[2020]{Primary 13F60, Secondary 13C11}
\hypersetup{pdftitle={Cluster algebras without strongly positive bases},pdfauthor={Qiyue Tang}}

\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}

\begin{document}
\begin{abstract}
In every rank at least four we construct a connected skew-symmetric
coefficient-free cluster algebra without a strongly positive basis.
This disproves the Strong Positivity Conjecture as stated by Fomin
and Pylyavskyy (2012) and Williams (2012). In the same ranks we
construct connected skew-symmetric cluster algebras with principal
coefficients that are not flat over their coefficient rings. We give
nonflat examples in ranks two and three with two non-inverted frozen
variables. For semifield coefficients we reduce the existence problem
to geometric type and prove existence in rank two.
\end{abstract}
\maketitle
{\small\tableofcontents}

\section{Introduction}

A cluster algebra comes with many polynomial subalgebras, one for each
cluster. The monomials in their generators are the \emph{cluster monomials}.
Can one complete these monomials to a basis in which multiplication has
nonnegative structure constants?

Fomin posed this question in his Paris lectures of April 2012
\cite[Conjecture 6]{Fo}. Fomin and Pylyavskyy
\cite[Conjecture 9.10]{FP} formulated the Strong Positivity Conjecture
for skew-symmetric cluster algebras of geometric type over $\C$, and Williams
\cite[Conjecture 2.32]{W} formulated it for arbitrary cluster algebras.
Their preprints appeared in October and December 2012, respectively.
Both cited versions describe the conjecture as folklore and ask for an
additive basis. The same coefficient-free family answers both
questions in the negative.

\subsection{Results}
Throughout, $\A$ is the ordinary cluster algebra, generated over its
coefficient ring $R$ by the mutable cluster variables. Its rank is the
number of mutable variables in a cluster. We take $k=\Z$ or $\C$ and
write $k_+=\N$ or $\R_{\geq0}$, respectively, with $0\in\N$.
Write $R_+$ for the elements of $R$ whose coefficients in the standard monomial
or group basis belong to $k_+$. A \emph{strongly positive basis}
is an $R$-module basis containing the cluster monomials, including $1$,
with all structure constants in $R_+$. Cluster monomials here use
only mutable variables. In the coefficient-free case $R=k$, so the
basis in question is a $\Z$-basis or a vector space basis over $\C$.
With frozen variables, freeness over the coefficient ring is an
additional requirement. For instance, a basis over $k[u,v]$ gives
a $k$-basis by multiplication by all $u^i v^j$ with $i,j\geq0$.

\pagebreak[3]

\begin{theorem}\label{main}
The following statements hold for $k=\Z$ and for $k=\C$.
\begin{enumerate}[leftmargin=3.2em,itemsep=2pt,topsep=3pt]
\item[\textup{(1)}] There is a rank-two cluster algebra with non-inverted
frozen variables $u,v$ which is not flat over $k[u,v]$.
\item[\textup{($1'$)}] Every rank-two cluster algebra with coefficients
in a semifield $\PP$ has a strongly positive basis over $k[\PP]$.
\item[\textup{(2)}] One can adjoin two non-inverted frozen variables $u,v$
to the Markov quiver so that the resulting rank-three cluster algebra
is not flat over $k[u,v]$.
\item[\textup{(3a)}] For each $n\geq4$ there is a connected
skew-symmetric coefficient-free cluster algebra of rank $n$ without
a strongly positive basis.
\item[\textup{(3b)}] For each $n\geq4$ there is a connected
skew-symmetric cluster algebra of rank $n$ with principal coefficients
which is not flat over $k[y_1^{\pm1},\ldots,y_n^{\pm1}]$.
\item[\textup{(4)}] Let $y\in\PP^n$ be a coefficient tuple in a semifield
$\PP$. Equip the subgroup $H=\langle y_1,\ldots,y_n\rangle$ with
tropical addition using any free basis. For a fixed exchange matrix
$B$, the algebras with initial data $(B,y)$ over $\PP$ and over $H$
admit strongly positive bases simultaneously.
\end{enumerate}
\end{theorem}

In (1), (2) and (3b) there is thus no module basis at all over the
indicated coefficient ring. Part (3a) concerns the case in which a
basis exists and one must rule out every choice of basis with the
required positivity. Over $\Z$ freeness follows from the Laurent
phenomenon, since a subgroup of a free abelian group is free.
The families in (3a) and (3b) have different exchange matrices. An earlier version of this paper \cite{Tang} gave
coefficient-free examples starting in rank eight.

\subsection{Background}
Fomin and Zelevinsky introduced cluster algebras in connection with
canonical bases and total positivity \cite[\S1]{FZI}. The base affine
space for $\mathrm{SL}_3$ already illustrates the question. Its coordinate
ring has generators $x_i,y_i$ for $1\leq i\leq3$ and, with suitable signs,
one relation $x_2y_2=x_1y_1+x_3y_3$. Taking $x_2y_2$ as leading term
gives a basis consisting of the monomials not divisible by $x_2y_2$.
Reduction by the relation computes products using only addition.

The Laurent phenomenon \cite[Theorem 3.1]{FZI} expresses every cluster
variable as a Laurent polynomial in any cluster. Strong positivity
would imply nonnegativity of all its coefficients. One need only
clear the denominator by a cluster monomial and use uniqueness of
basis coordinates \cite[\S9]{FP}. Lee and Schiffler \cite{LS} proved
Laurent positivity in the skew-symmetric case, and Gross, Hacking, Keel
and Kontsevich \cite[Corollary 0.4]{GHKK} proved it for
skew-symmetrizable exchange matrices. The separation formula
\cite[Theorem 3.7]{FZIV} passes this positivity from principal to
arbitrary semifield coefficients.

For connected coefficient-free cluster algebras of rank two and of
finite or affine type, Sherman
and Zelevinsky \cite[Theorems 2.3, 2.7 and 2.8]{SZ} constructed bases
whose nonnegative integral span consists precisely of the elements
Laurent nonnegative in every cluster. Closure of this span under
multiplication gives strong positivity. Lee, Li and Zelevinsky
\cite{LLZ} constructed the greedy basis in arbitrary connected rank two.
Cheung, Gross, Muller, Musiker, Rupel, Stella and Williams \cite{CG}
identified it with the theta basis. For unpunctured surfaces with at
least two marked points, Musiker, Schiffler and Williams
\cite[Theorem 1.1 and Conjecture 1.4]{MSW} constructed two bases with
principal coefficients and conjectured that both have nonnegative
structure constants.
Thurston \cite{Th} proved positivity for the bracelets basis of the
surface skein algebra at $q=1$.

There are two difficulties in passing from such results to the general
question. First, a negative coefficient in a product rules out a given
basis. The web bases in \cite[Proposition 9.11]{FP} provide examples.
A change of basis may remove such a coefficient. Second, the algebra
spanned by a positive basis matters. The upper cluster algebra is the
intersection of the Laurent rings of all clusters \cite{BFZ}. With
principal coefficients, the theta functions of
\cite[Theorem 0.3]{GHKK} give a positive $\C$-basis of the middle algebra,
which lies between the ordinary and upper cluster algebras. Membership
in the ordinary algebra requires an expression as a polynomial in
cluster variables over the coefficient ring.

\subsection{The obstructions}
For (1), (2) and (3b) we exhibit $K\notin\A$ and relatively prime
$f,g\in R$ with $fK,gK\in\A$. In (3b) a specialization of $K$ is a
homogeneous Laurent polynomial of degree three. Degrees and parities
restrict the possible products, which we compare modulo the fourth
power of an exchange polynomial.

For (3a) we find a linear relation on Laurent coefficients valid on the
entire ordinary algebra. It forces two particular monomials of a product
to occur together in any positive decomposition. A second expression
for the product separates them. The main point is to bound the degrees
of cluster variables along arbitrary mutation paths.

\begin{problem}\label{question}
Find a necessary and sufficient condition on a seed and its coefficient
ring for the ordinary cluster algebra to admit a strongly positive basis.
\end{problem}

\subsection*{Acknowledgements}
I thank Mingze Li for very useful discussions.

\section{Mutation and two elementary criteria}\label{rules}
Write $[c]_+=\max(c,0)$. In geometric type we use an extended
matrix $\widetilde B=(b_{ij})$ with $n$ columns, whose first $n$
rows form the exchange matrix $B$. Thus $DB$ is skew-symmetric for
some positive diagonal matrix $D$. The variables $x_i$ in a seed are
algebraically independent. Rows below $B$ correspond to frozen
variables. At a mutable position $j$ replace $x_j$ by $x'_j$ and
$\widetilde B$ by $\widetilde B'$ according to
\begin{align}
 x_j x'_j&=\prod_i x_i^{[b_{ij}]_+}+\prod_i x_i^{[-b_{ij}]_+},
 \label{ex}\\
 b'_{ir}&=\begin{cases}
 -b_{ir}&i=j\ \text{or}\ r=j,\\
 b_{ir}+[b_{ij}]_+ b_{jr}+b_{ij}[-b_{jr}]_+&\text{otherwise}.
 \end{cases}\label{mut}
\end{align}
We label positions by their initial variables. Two positions are
adjacent if the entry between them is nonzero. Mutation is involutive,
and mutations at nonadjacent positions commute by \eqref{ex}--\eqref{mut}.
Principal coefficients mean $\widetilde B=\left(\begin{smallmatrix}B\\I_n\end{smallmatrix}\right)$ initially,
with all frozen variables inverted. In polynomial coefficient rings
we take only nonnegative powers of frozen variables.

If degrees $d_i$ in an abelian group satisfy $\sum_i b_{ir}d_i=0$
for every $r$, then
\begin{equation}\label{degree}
 d_j+d'_j=\sum_i[b_{ij}]_+d_i=\sum_i[-b_{ij}]_+d_i .
\end{equation}
Indeed the exchange is homogeneous. In the new column $r\ne j$,
the last term of \eqref{mut} sums to zero and the middle correction
is $b_{jr}(d_j+d'_j)$, exactly compensating the change in row $j$.
Thus these degrees propagate through every mutation.

We call a product of cluster variables from arbitrary clusters a
\emph{word}. The words span $\A$ over $R$. We use the Laurent
phenomenon throughout. One useful consequence is the following.
If a position $P$ stays unmutated along a path, the variables at the
end are polynomial in $P$ over the Laurent ring of the other initial
variables. Indeed the order at $P=0$ of every other variable stays
zero. At each exchange at least one summand has order zero, and the
leading coefficients are positive at positive real values of the
remaining initial variables, so cancellation is impossible. This
argument applies starting from either end of the path. Applied to
each frozen variable, it also shows that in the polynomial convention
every Laurent expansion has coefficients in the polynomial ring.
Any two seeds reached without mutating $P$ are joined by such a path,
by reversing the first path and following the second.

\begin{lemma}\label{clear}
Every element of a strongly positive basis has Laurent coefficients in
$R_+$ in every cluster. If it occurs in the expansion of a word, then
each of its Laurent monomials, multiplied by any monomial of its basis
coefficient, occurs in the word.
\end{lemma}
\begin{proof}
Multiply the basis element by a monomial in the chosen cluster to
clear all mutable denominators. The resulting polynomial is a linear
combination of cluster monomials, hence already a basis expansion.
Its coefficients are nonnegative by positive multiplication.
The last assertion follows by expanding the word in the basis and
then each summand in the given cluster.
\end{proof}

\begin{lemma}\label{flat}
Let $R\subseteq\A\subseteq F$ be rings with $F$ a field, and let
$K\in F$. Suppose $f,g\in R$, $f\ne0$, and $g$ is a non-zero-divisor
modulo $f$. If $\A$ is flat over $R$, then $fK,gK\in\A$ imply $K\in\A$.
\end{lemma}
\begin{proof}
Tensor multiplication by $g$ on $R/fR$ with $\A$. By flatness this
gives an injection on $\A/f\A$. Since $g(fK)=f(gK)$, we have
$fK\in f\A$. Cancel $f$ in the field.
\end{proof}

\section{Two non-inverted frozen variables}\label{low}

\begin{proof}[Proof of Theorem~\ref{main}\textup{(1), (2)}]
Take, respectively, the extended exchange matrices
\begin{equation}\label{lowmat}
 \left(\begin{array}{rr}0&2\\-2&0\\\hline 0&2\\4&-6\end{array}\right),
 \qquad
 \left(\begin{array}{rrr}0&2&-2\\-2&0&2\\2&-2&0\\\hline
 0&2&-2\\4&-6&2\end{array}\right).
\end{equation}
The last two rows correspond to $u,v$. In an ambient rational
function field take the initial variables to be
$u^{-1}v^3 X_0,v^2 X_1$ and, in rank three, $A$. In rank two put
$A=1$. Give $X_0,X_1,A$ degree zero and $u,v$ the two unit degrees.
This is a change of variables in the field. The coefficient ring
remains $k[u,v]$.

The degree rows in rank three are $(-1,0,0,1,0)$ and
$(3,2,0,0,1)$. In rank two omit the third entry. Both rows
annihilate the corresponding matrix in \eqref{lowmat}.
Each cluster variable is therefore $u^a v^b X$, where $X$ is the
corresponding coefficient-free variable, as is seen by setting
$u=v=1$. The mutable matrix changes sign at every mutation.
In each coordinate the new degree is twice the maximum of the two
other degrees minus the old degree. Indeed, the frozen row in that
column compensates for the difference of the two mutable monomial
degrees in \eqref{ex}. In rank two the missing degree is zero.

Mutating only the first two positions gives consecutive pairs in
the sequence
\[
 X_{m-1}X_{m+1}=X_m^2+A^2,\qquad
 x_m=u^{|m|-1}v^{|m-4|-1}X_m\quad(m\in\Z).
\]
Here $x_m$ denotes the corresponding variable with coefficients.
The formula follows from the initial degrees and
$|j-1|+|j+1|-2=2\max(|j|-1,0)$.
Set
\[
 Z=X_{m-1}X_{m+2}-X_mX_{m+1}
   =A^2\frac{X_m^2+X_{m+1}^2+A^2}{X_mX_{m+1}} .
\]
The fraction is $(X_{m-1}+X_{m+1})/X_m$ and also
$(X_m+X_{m+2})/X_{m+1}$, so $Z$ is independent of $m$. For $A=1$ it is the element
$z$ of \cite[(2.8)]{SZ}. Taking $m=1,2$ gives
\[
 uv^3 Z=x_0x_3-x_1x_2,\qquad
 u^3v Z=x_1x_4-x_2x_3 .
\]
We claim that $uvZ\notin\A$.

For a bidegree $(a,b)$ put $c=a+b$. The value of $c$ on $x_m$ is
$|m|+|m-4|-2\geq2$, with equality precisely for $0\leq m\leq4$.
In rank three consider a mutation sequence without consecutive
repetitions. At the first mutation of $A$ the new value of $c$ is
at least twice the larger of the other two values. It is thus
strictly larger than both. At every subsequent mutation the previous
maximum is retained at one of the two other positions. The inequality
$c'_j\geq2\max_{i\ne j}c_i-c_j$ shows inductively that the new value
is again the unique maximum. All variables so created have $c>2$.

Consequently a word contributing to bidegree $(1,1)$ can use only
powers of $A$ and at most one $x_m$. Of the five possibilities only
$x_2$ has both coordinates at most one. The component is therefore
contained in $uv(k[A]+k[A]X_2)$. Changing the sign of $X_1$ fixes
$X_2=(X_1^2+A^2)/X_0$ and negates $Z$. This proves the claim.
Apply Lemma~\ref{flat} with $K=uvZ$, $f=u^2$ and $g=v^2$.
\end{proof}

\section{Principal coefficients}\label{principal}
For $m\geq0$ take mutable variables $a,b,p,q,z_1,\ldots,z_m$ and
exchange matrix
\begin{equation}\label{square}
 \begin{pmatrix}M&-N^t\\N&0\end{pmatrix},
 \qquad M=\mat{0&0&-2&2\\0&0&2&-2\\2&-2&0&0\\-2&2&0&0},
 \qquad N_{j\bullet}=(-2,2,0,0).
\end{equation}
All nonzero entries have absolute value two. We first study the
coefficient-free algebra of $M$.

\subsection{A missing element of degree three}
Put $S=a^2+b^2$, $T=p^2+q^2$. We will show that
\begin{equation}\label{cubic}
 H=\frac{S^3T^3}{b^3p^3q^3}
\end{equation}
lies outside the ordinary algebra. Give $a,b$ bidegree $(1,0)$ and
$p,q$ bidegree $(0,1)$. Their total degrees are all one. For
\eqref{square} extend both degrees by zero on the $z_j$. In addition,
we can record the parities of the four exponents separately. All
mutable entries remain even by \eqref{mut}, so a variable at a given
position has the same parity vector as the initial variable there.

\begin{lemma}\label{one}
In the coefficient-free algebra of \eqref{square} every cluster
variable has nonnegative total degree. The only variables of degree
zero are the initial $z_j$. Every variable of degree one
can be obtained by mutating only the first four positions.
For $M$ alone the degree-one variables are the entries of the pairs
$X_j$, $j\in\Z$, determined by
\begin{equation}\label{pairs}
 X_0=(a,b),\quad X_1=(p,q),\qquad
 X_{j-1,\ell}X_{j+1,\ell}=X_{j,1}^2+X_{j,2}^2\quad(\ell=1,2).
\end{equation}
\end{lemma}
\begin{proof}
Take a shortest path producing the variable in question. At each
step the largest degree $r$ of a neighbour of the pivot is at least
one and at least the pivot degree $d$. The new degree is then at
least $2r-d\geq r$ by \eqref{degree} and evenness.

To justify the assertion inductively, look back to the previous
mutation of the pivot, or to the start if there was none. If an
intervening mutation was adjacent to the pivot when performed, take
the last such mutation. Its new degree was at least $\max(1,d)$ by
induction. Its position stays adjacent, with that degree, since
subsequent nonadjacent mutations leave the pivot row unchanged.
If there was no intervening adjacent mutation, two mutations of
the pivot would commute together and cancel. For a first mutation
its original degree-one neighbour is still present. This proves the
assertion. In particular the first mutation at any $z_j$ produces
degree at least two.

A step producing degree one commutes past an immediately preceding
step producing higher degree, since these two positions cannot be
adjacent. For a degree-one target, move all higher-degree steps to
the end. None creates the target, so minimality excludes all of
them. In particular no $z_j$ is mutated. For $M$, after flipping
one position the two positions of the opposite pair are joined by
four arrows. A flip at either would produce degree at least three.
The only possible continuation at degree one flips the partner
of the first position. The two flips together negate $M$, since
the corrections to the opposite pair cancel. Another mutation in
the same pair would commute back to its previous occurrence and
cancel. Alternating the pairs
in either direction gives \eqref{pairs}, including each intermediate
single flip.
\end{proof}

\begin{lemma}\label{missing}
The element $H$ in \eqref{cubic} is not in the ordinary coefficient-free
cluster algebra of $M$.
\end{lemma}
\begin{proof}
Write $\alpha=S/(pq)$, $\beta=T/(ab)$ and let $\sigma$ exchange
the two entries of a pair. The solution to \eqref{pairs} is
\begin{align*}
 X_{2r}&=\alpha^{r(r-1)}\beta^{r^2}\sigma^r(a,b),\\
 X_{2s+1}&=\alpha^{s^2}\beta^{s(s+1)}\sigma^s(p,q).
\end{align*}
Indeed the adjacent even pairs have opposite permutations, so the
product of the entries in the same position is
$ab\,\alpha^{2r^2}\beta^{2r(r+1)+1}$ for indices $2r,2r+2$.
This is the sum of squares in $X_{2r+1}$. For indices $2r-1,2r+1$
the product is $pq\,\alpha^{2r(r-1)+1}\beta^{2r^2}$, the sum of
squares in $X_{2r}$. These identities and the initial pairs suffice.
In particular $X_j$ has bidegree $(1-j,j)$.

Project a putative expression for $H$ to bidegree $(3,0)$ and parity
$(0,1,1,1)$ in the order $a,b,p,q$. Each word must use the positions
$b,p,q$ at least once. By Lemma~\ref{one} it therefore has precisely
three factors of degree one, one at each of these positions. Their
indices in \eqref{pairs} are $2r,2s+1,2t+1$, with $r+s+t=-1$.
Their product contains the factor $S^d$, where
$d=r(r-1)+s^2+t^2$. Work modulo $S^4$ in
$k[a^{\pm1},b^{\pm1},p^{\pm1},q^{\pm1}]$.
For $d\leq3$ one has $-1\leq r\leq2$ and $|s|,|t|\leq1$.
Substituting $t=-1-r-s$ leaves just
\[
\begin{array}{ccl}
 d &(r,s,t)&\text{product}\\ \midrule
 1&(0,-1,0),\ (0,0,-1)& bSq/p,\ bSp/q\\
 2&(-1,0,0),\ (1,-1,-1)& S^2T/(bpq)\ \text{in both cases}.
\end{array}
\]
Divide the original equality in the Laurent ring by $S$ and
then reduce modulo $S$. The two entries of the first row after
division are independent by their distinct $p$-powers.
Their coefficients must vanish. Dividing next by $S^2$ and
reducing modulo $S$ forces the combined coefficient in the second
row to vanish as well. Here the Laurent ring modulo $S$ is free
over $k[b^{\pm1},p^{\pm1},q^{\pm1}]$ with basis $1,a$,
since $a^2=-b^2$ makes $a$ invertible. The putative expression would give
$H\equiv0\pmod{S^4}$, whereas $H/S^3=T^3/(b^3p^3q^3)$ is
nonzero modulo $S$.
\end{proof}

\subsection{Two multiples}
Now put principal coefficients on \eqref{square}. Denote the first
four coefficient variables by $e,f,h,i$, and put $Z=\prod_j z_j$,
with empty product one. We use the following ten exchanges. In each
row the first column lists the mutations already made, in order.
The displayed replacements in that row are alternatives from that seed.
\begin{equation}\label{ten}
\begin{array}{c@{\quad}ll}
 \text{path}&\multicolumn{2}{c}{\text{exchanges}}\\\midrule
 \varnothing&aA=ep^2+Z^2q^2&bB=p^2+fZ^2q^2\\
 \varnothing&pP=a^2+hb^2&qQ=ia^2+b^2\\
 pq&aC=Z^2P^2+eh^2Q^2&bD=fi^2Z^2P^2+Q^2\\
 ab&pF=hf^2A^2+B^2&qV=A^2+e^2iB^2\\
 pqab&PU=C^2+e^2h^3D^2&QW=f^2i^3C^2+D^2 .
\end{array}
\end{equation}
Each pair of mutations negates the four-by-four block.
For any additional row $(r,s,t,\ell)$ its first four entries after $pq$
are
\[
 (r+2[t]_+-2[-\ell]_+,\ s-2[-t]_++2[\ell]_+,\ -t,-\ell).
\]
After $ab$ from the original seed they are
$(-r,-s,t-2[-r]_++2[s]_+,\ell+2[r]_+-2[-s]_+)$.
After $pq$ use the latter rule with the signs of the four-by-four
block reversed, equivalently negate the input and output of that rule.
Substituting the four unit rows and $(-2,2,0,0)$ gives \eqref{ten}.
The remaining principal rows restrict to zero on these four columns.

Put $u=ef$, $v=hi$, $w=uv^2$ and
\[
 K=\frac{BD}{b}(pQ+fiZ^2qP).
\]
We claim
\begin{align}
 (1-u^2)K
 &=D\big[QF-f^2PV+(v-1)(u-1)^2 fZ^2pq\big],\label{mult1}\\
 (w^2-1)K
 &=B\big[vf^2i^2Uq-Wp+(v-1)(w-1)^2 fiZ^2PQ\big].\label{mult2}
\end{align}
Let $Y,X$ be the brackets in \eqref{mult1}, \eqref{mult2}, respectively.
We use
\begin{equation}\label{bin}
 (rx+sy)^2+(r-s)^2xy=(x+y)(r^2x+s^2y),
 \qquad ipP-qQ=(v-1)b^2.
\end{equation}
First $h qQ-pP=(v-1)a^2$. Substituting $pF,qV$ gives
\begin{align*}
 pqY
 &=(1-u^2)qQ B^2+(v-1)
 \big[(faA)^2-u^2(bB)^2+(u-1)^2 fZ^2p^2q^2\big]\\
 &=(1-u^2)B\big[qQ B+(v-1)fZ^2q^2 b\big]\\
 &=(1-u^2)\frac{B}{b}\,pq(pQ+fiZ^2qP).
\end{align*}
Indeed $faA=ux+y$ and $bB=x+y$ with $x=p^2$, $y=fZ^2q^2$,
so \eqref{bin} gives the second line. Likewise
$v qQ-i pP=i(v-1)a^2$. Substituting $PU,QW$ yields
\begin{align*}
 iPQX
 &=(w^2-1)qQ D^2+(v-1)
 \big[(fi^2aC)^2-(bD)^2+(w-1)^2fi^2Z^2P^2Q^2\big]\\
 &=(w^2-1)D\big[qQ D+(v-1)Q^2 b\big]\\
 &=(w^2-1)\frac{D}{b}\,iPQ(pQ+fiZ^2qP).
\end{align*}
Here $fi^2aC=x+wy$, $bD=x+y$ with $x=fi^2Z^2P^2$, $y=Q^2$.
This proves both identities.

\begin{proof}[Proof of Theorem~\ref{main}\textup{(3b)}]
The variables $u,v,f,i$ are Laurent coordinates in place of $e,f,h,i$.
Modulo $1-u^2$ the second multiplier is $v^4-1$, a non-zero-divisor
by its leading coefficient in $v$. By Lemma~\ref{flat}, flatness
would imply $K\in\A$.

Specialize the principal coefficients to one. Exchange along any path
specializes to coefficient-free exchange, since the denominators are
nonzero rational functions after specialization. The image of $K$
has degree three and parity $(0,1,1,1)$ in the first four variables.
Indeed $B,D$ both have degree one and parity that of $b$, and
$pQ,qP$ have parity that of $pq$. Project any expression by words
to this degree and parity. As in Lemma~\ref{missing}, three
degree-one factors at $b,p,q$ are required. All remaining factors
must have degree zero. By Lemma~\ref{one} the latter are initial
$z_j$, and the former can be obtained by mutations at the four
original positions. Setting the $z_j$ to one in these words therefore
gives elements of the ordinary algebra of $M$.

Under these two specializations $B=T/b$, $P=S/p$, $Q=S/q$,
$D=S^2T/(bp^2q^2)$ and $pQ+qP=ST/(pq)$. Thus $K$ specializes
to $H$, contradicting Lemma~\ref{missing}. The matrix \eqref{square}
is connected and skew-symmetric for every $m=n-4\geq0$.
\end{proof}

\section{A coefficient-free family and its mutation paths}\label{paths}

Fix $\ell\geq1$. Use the variables $a,b,P,q_1,\ldots,q_\ell$.
The skew-symmetric exchange matrix has the following restriction
to $a,b,P,q_j$ for every $j$, with no edges between the $q_j$.
\begin{equation}\label{matrix}
 \mat{0&1&-5&3\\-1&0&5&-3\\5&-5&0&0\\-3&3&0&0}.
\end{equation}
Call the positions of $a,b$ the two \emph{inner} positions and the
others \emph{outer}. Set $q=q_1$, $t=\prod_{j=1}^{\ell}q_j^3$.
We shall use the cluster variables
\begin{equation}\label{vars}
\begin{aligned}
 p&=(a^5+b^5)/P, & Q&=(a^3+b^3)/q,\\
 D&=(P^5+bt)/a, & E&=(P^5+at)/b,\\
 C&=(D+t)/b=(E+t)/a,\\
 F&=(D^5+t^5)/P, & I&=(E^5+t^5)/P .
\end{aligned}
\end{equation}
They arise from the paths $P,q,a,b,ab,aP,bP$, respectively.
Use the gradings
\[
\begin{array}{c|ccc}
 &a,b&P&q_j\\\midrule
 U&1&1/5&0\\
 V_i&-1&0&\delta_{ij}/3\\
 h=2U+\ell^{-1}\sum_i V_i&1&2/5&1/(3\ell)
\end{array}
\]
where $1\leq i\leq\ell$. The rows annihilate \eqref{matrix} with
all the $q_j$ included. Write
\[
 T_0=\frac{43}{5}-\frac1{3\ell}.
\]

\begin{proposition}\label{cut}
Every cluster variable has nonnegative $h$-degree. Every cluster
variable of $h$-degree at most $T_0$, apart from $p,F,I$, can be
obtained without mutating $P$.
\end{proposition}

\subsection{Inner mutations}
We work with full seeds up to interchange of the two inner labels.
An \emph{orbit} consists of the seeds reachable from one seed by inner
mutations alone. Write $\lambda$ for the absolute value of the entry
between the inner positions. This is constant on an orbit. Within an
orbit we need only consider alternating paths, since equal consecutive
mutations cancel.

For later use, attach weight $w_P=5$ to $P$ and $w_{q_j}=3$ to $q_j$.
At every seed the row and column at an outer position $r$ are divisible
by $w_r$. An entry between distinct outer positions $r,s$ is divisible
by $w_rw_s$. Both assertions follow by induction from \eqref{mut},
since each correction is a signed product of entries from the row
and column in question, or zero.

If $\lambda=0$ the two mutations commute. If $\lambda=1$ the orbit
is traversed by five mutations. We check the return of the full seed.
Order the inner positions so that the upper entry is one. Mutate
the first and interchange them. The inner block remains
$J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$,
and the two inner entries of each outer column transform by
\[
 (u,v)\longmapsto(v+\min(0,u),-u).
\]
This map permutes the rays generated by
$(0,1),(1,0),(0,-1),(-1,0),(-1,1)$ cyclically and is linear on
each cone between consecutive rays. Thus its fifth power is the
identity. The matrix has rank two initially, since the sum of the
first two rows and each outer row are multiples of $(1,-1,0,\ldots,0)$. Mutation
preserves rank, being the congruence $B\mapsto LBL^t$ with $L$
the identity except for the pivot column $j$, where $L_{jj}=-1$
and $L_{ij}=[b_{ij}]_+$ for $i\ne j$. Hence in
$\left(\begin{smallmatrix}J&R\\-R^t&S\end{smallmatrix}\right)$
we have $S=-R^tJ^{-1}R$. The whole matrix returns.

For the variables use the ratios $\prod_i x_i^{b_{ij}}$ of the
two exchange monomials. By \eqref{ex}--\eqref{mut} the inner ratios
transform by $(u,v)\mapsto(uv/(1+u),1/u)$. The successive first
coordinates are
\[
 \frac{uv}{1+u},\quad\frac{v}{1+u+uv},\quad
 \frac1{u(1+v)},\quad\frac1v,\quad u .
\]
Thus both ratios return. Each recovers the other inner variable
from the matrix and the fixed outer variables, proving the assertion.

In particular the initial orbit has the following exchanges.
We list the variable replacing $P$ and the numerator for replacing
$q_i$. The ordered inner pairs follow successive alternating
mutations starting at $a$.
\begin{equation}\label{initial}
\begin{array}{c|ccccc}
 &(a,b)&(D,b)&(D,C)&(E,C)&(E,a)\\\midrule
 P\ \text{replacement}&p&F&F&I&I\\
 q_i\ \text{numerator}&a^3+b^3&(bD)^3+P^{15}
 &D^6+P^{15}C^3&E^6+P^{15}C^3&(aE)^3+P^{15}
\end{array}
\end{equation}
Indeed the inner entries of the $P$-column are
$(-5,5),(5,0),(5,0),(-5,0),(-5,0)$.
Those of a $q_i$-column are
$(3,-3),(-3,-3),(-6,3),(6,-3),(3,3)$.
The entries in row $P$ of these latter columns are
$0,15,15,-15,-15$ by \eqref{mut}. Identical inner entries for
all $q_i$ keep the edges between them zero.
The inner degrees are one except for $h(C)=0$. The replacements of
$P$ have degree $23/5$, and those of $q_i$ have degree
$3-1/(3\ell)$ or $6-1/(3\ell)$. In particular all outer mutations
in this orbit increase the degree at their position.

\subsection{Comparing two decreases}
In the rest of this section degree means $h$-degree. Call a mutation
a descent if its new degree is at most its old degree, and an ascent
if the reverse inequality holds. Equality is allowed in both.
At a seed with nonnegative degrees, if a descent at an outer position $r$ has
old degree $H$, every neighbour of degree $x$ satisfies
\begin{equation}\label{ineq}
 w_r x\leq2H .
\end{equation}
Indeed one of the sums in \eqref{degree} contains that neighbour.
The same bound holds for an ascent with $H$ its new degree.

\begin{lemma}\label{peak}
Suppose all degrees on an orbit are nonnegative and its outer degrees
are positive. Given two outer descents on this orbit, one can commute
each past inner mutations to bring them to the same seed. There they
either coincide or commute.
\end{lemma}
\begin{proof}
Denote the positions by $r,s$ and their degrees by $H,K$.
Minimize the inner distance between the two seeds by such commutations.
If the distance is positive, the first inner mutation of a shortest
path is adjacent to $r$ at the start, and the last to $s$ at the end.
Otherwise the distance could be shortened. In distance one, with
old and new inner degrees $x,x'$, this gives
\[
 3\max(H,K)\leq x+x'\leq 2(H+K)/3 ,
\]
which is impossible. If $\lambda=0$, either mutation of a shortest
path of length two can be placed first or last. Its two degrees are
unchanged by the other mutation, giving the same contradiction.

For $\lambda\geq2$ list successive pairs as
$(a_{-1},a_0),(a_0,a_1),\ldots,(a_{d-1},a_d)$.
By \eqref{degree}, $a_{j-1}+a_{j+1}\geq\lambda a_j\geq2a_j$,
so the successive differences are nondecreasing.
But $a_{-1}\leq2H/3$ and $a_1\geq3H-a_{-1}\geq7H/3$.
At the other end $a_d\leq2K/3$ and $a_{d-2}\geq7K/3$.
These give opposite strict inequalities for the first and last
two-step differences.

It remains to treat distance two in the pentagon. Write the pairs as
$(x,y),(x',y),(x',z)$. We have
\[
 x\leq2H/3,\qquad x'\geq7H/3,\qquad
 z\leq2K/3,\qquad y\geq7K/3 .
\]
If $s$ is adjacent to the position of $x'$ at the end, then
$x'\leq2K/3$, so $H\leq2K/7$. The unit edge gives
$y\leq x+x'\leq2(H+K)/3<7K/3$, a contradiction.
Reversing the path shows that $r$ is not adjacent to the position
of $y$ at the start. The other way around the pentagon has length
three. Its first mutation commutes with $r$ and its last with $s$.
This reduces the distance to one.

The minimum distance is therefore zero. At the common seed distinct
adjacent descents would give $3H\leq2K$ and $3K\leq2H$, which is
impossible.
\end{proof}

\subsection{Growth along a shortest path}
Measure the length of a path by its number of outer mutations,
allowing inner mutations freely.

\begin{lemma}\label{propagate}
On a shortest path from the initial orbit to any orbit, all outer
mutations are ascents. All degrees on the orbits visited are
nonnegative, with positive outer degrees.
\end{lemma}
\begin{proof}
First consider an outer ascent at $r$ from an orbit with the stated
degree bounds. Let $H>0$ be its new degree and $w=w_r$.
We check the entire next orbit. If neither inner position is adjacent
to $r$, the inner mutations commute with the ascent throughout.
Otherwise consider a shortest inner path in the new orbit, placing
any initial commuting mutations before the ascent. At the first
noncommuting mutation the old and new degrees satisfy
\[
 x\leq 2H/w,\qquad x'\geq wH-x
\]
by \eqref{ineq} and \eqref{degree}. In particular $x'\geq x$.

If $\lambda\geq2$, the other inner degree $y$ satisfies
$2y\leq x+x'$, so $x'\geq y$. The successive differences from
$y,x'$ onwards are nondecreasing by \eqref{degree}.
For $\lambda=0$ the two mutations can be treated independently.
For $\lambda=1$, if both positions are adjacent to $r$, the fifth
degree of the pentagon is at least $x'-y\geq(w-4/w)H$.
If just one is adjacent, flip the other either before or after
the ascent, by commutativity. The two original variables, the
commuting replacement and the two replacements at the adjacent
position, with and without that preliminary flip, account for
the five variables. The preliminary flip leaves the $r$-column
unchanged. Thus both replacements have degree at least $(w-2/w)H$.
They are precisely the two new variables obtained by going two
steps around the pentagon starting at the adjacent position.
We have also proved that, along a shortest inner segment beginning
with a noncommuting mutation, every newly created degree is at least
\begin{equation}\label{bound}
 (w-4/w)H .
\end{equation}
When $\lambda=0$ we put the inner flips commuting with the
preceding outer mutation first.

Now induct on the outer length. The initial orbit was checked in
\eqref{initial}. If the last outer mutation were a strict decrease,
it and the reverse of the preceding outer mutation would be descents
on the intervening orbit. By Lemma~\ref{peak} we may place them at
a common seed. Commuting an outer mutation past an inner one leaves
its source and target orbits unchanged. Equal mutations cancel,
contrary to minimality. Distinct ones commute, so the strict decrease
can be made first. The reordered path is still shortest, as is every
prefix. This contradicts the induction hypothesis on the shorter prefix. The first part of the proof now applies at every
step.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cut}]
Choose a path with the fewest outer mutations among all paths ending
at a seed containing the desired variable. It is shortest to its
final orbit, since one may move freely inside that orbit. We may
replace inner segments by paths with the same endpoints and exchange
consecutive commuting mutations. Label each outer mutation so as to
follow it through these operations. The variable it creates and its
degree are unchanged.

If there is no outer mutation, the claim follows from the initial orbit.
Otherwise consider consecutive outer mutations at $r,s$, producing degrees
$H,K$. Minimize the number of intervening inner mutations without
changing the outer order. Either the two outer mutations can now be
interchanged or
\begin{equation}\label{growth}
 K\ \geq\ \frac{w_s}{2}(w_r-4/w_r)H\ \geq\ \frac52 H .
\end{equation}
Indeed at positive inner distance the first inner mutation must be
adjacent to $r$ and the last to $s$, or we could shorten the segment.
For $\lambda=0$ either inner order is available. Apply \eqref{bound}
to the last new inner degree and \eqref{ineq} to the ascent at $s$.
At distance zero equal positions cancel, contradicting minimality,
and adjacent positions give $K\geq w_sw_rH/2$ by divisibility.

An outer mutation producing the smallest degree can therefore be
moved to the beginning of the outer order. By \eqref{initial} every
outer mutation produces degree at least $8/3$. Likewise one producing
the largest degree can be moved to the end. Shorten the final inner
segment and move any initial flips commuting with the last outer
mutation to before it. By minimality the target cannot already be
present immediately before this outer mutation. Thus the last outer
mutation either creates the target or is followed by an inner
mutation creating the target with degree at least $(w_r-4/w_r)H>H$
by \eqref{bound}, where $r,H$ now refer to the last outer mutation.
Consequently, for a target of degree at most $T_0$, every outer
degree produced is at most $T_0$.

If a mutation at $P$ occurs, move it to the beginning of the outer
order. Indeed, any predecessor obstructing this would force its
degree to be at least $(5/2)(3-4/3)(8/3)=100/9>T_0$ by
\eqref{growth}. Thus it creates $p,F$ or $I$. The same mutation
can be moved to the end, since $(5-4/5)(8/3)=56/5>T_0$ rules out
any obstructing successor by \eqref{growth}. This last inequality
and \eqref{bound} also exclude a new inner target. Hence the
mutation at $P$ itself creates the target. Nonnegativity follows
from Lemma~\ref{propagate}.
\end{proof}

\section{An alternating sum of Laurent coefficients}\label{alternating}
Use the cluster $(a,b,p,q_1,\ldots,q_\ell)$ and let
$e_i=a^ib^{-1-i}$ for $i\in\Z$. For a Laurent monomial $m$ write
$[m]f$ for its coefficient in $f$. Define
\[
 \pi(f)=\sum_{i\in\Z}[e_i p t^5/q]f\,e_i .
\]
The selected monomials have multidegree
\begin{equation}\label{delta}
 (U,V_1,\ldots,V_\ell)=(19/5,2/3,1,\ldots,1)
\end{equation}
and hence degree $T_0$ for $h$. Conversely, in this multidegree
the condition that $p$ have exponent one forces the sum of the $a,b$ exponents to
be $-1$, since $U(p)=24/5$. As $V_j(p)=-5$, the exponent of
$q_j$ is then $15-\delta_{1j}$. Thus $\pi$ takes the entire
coefficient of $p$ in this multidegree and removes $t^5/q$.

\begin{lemma}\label{vanish}
For every $f\in\A$ one has $\pi(f)(-1,1)=0$.
\end{lemma}
\begin{proof}
It suffices to take a word of multidegree \eqref{delta}.
By Proposition~\ref{cut} each factor other than $p,F,I$ can be
obtained without mutating $P$. There is at most one exceptional
factor, as $2(23/5)>T_0$. Write $M$ for the product of all
nonexceptional factors. It is polynomial in $P$ over the Laurent
ring of the other variables in every cluster reached without
mutating $P$, by Section~\ref{rules}. In particular $M$ alone has
zero projection, since $P=(a^5+b^5)/p$.

Let $M_0$ denote the value at $P=0$ in the initial cluster. The
coefficients of $p$ in $pM,FM,IM$ are, respectively,
\[
 M_0,\qquad t^5a^{-5}M_0,\qquad t^5b^{-5}M_0 .
\]
Indeed $D|_{P=0}=bt/a$, and the constant term of $D^5+t^5$
is $t^5(a^5+b^5)/a^5$. Use $E$ for the last formula.

For $FM$ or $IM$ we have $(U+V_1)(M)=-1/3$, since
$U(F)=U(I)=-1/5$ and $V_1(F)=V_1(I)=5$.
Compute $M_0$ in the cluster with $q$ replaced by $Q$. Of the
remaining variables after setting $P=0$, only $Q$ has nonzero
$U+V_1$ degree, namely $-1/3$. Each term contains $Q$ to the
first power. Substituting $Q=(a^3+b^3)/q$ gives zero at $(-1,1)$.

For $pM$ we have $U(M)=-1$. Compute $M_0$ in the cluster
$(D,C,P,q_1,\ldots,q_\ell)$. Here $U(D)=0$, $U(C)=-1$, and
each surviving term contains $C$ to the first power. Substitution
at $P=0$ gives $D=bt/a$ and $C=(a+b)t/(ab)$. These are nonzero
in the rational function field, so taking the constant term in $P$
commutes with this substitution, even for negative powers before
specialization. Now $D$ is a Laurent monomial and $C$ vanishes at
$(-1,1)$. The three cases prove the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\textup{(3a)}]
Consider the four words
\[
 A=aFQ,\qquad L_j=pD^j C\,t^{4-j}/q\quad(1\leq j\leq3).
\]
All remaining powers of the $q_i$ are nonnegative. Taking the
constant terms just computed gives
\[
 \pi(A)=a^{-4}(a^3+b^3)=e_{-4}+e_{-1},\qquad
 \pi(L_j)=(b/a)^j(a+b)/(ab)=e_{-j-1}+e_{-j}.
\]
Put $S=a^2D^2+abDt+b^2t^2$ and $K=D^2-Dt+t^2$. We have the identity
\begin{equation}\label{relation}
 A-L_1+L_2-L_3
 =P^4\left[D^4Q+\frac tq\big((bD-at)S-a^4CK\big)\right].
\end{equation}
To verify it, multiply the left hand side by $Pq$, obtaining
\[
 a(a^3+b^3)(D^5+t^5)-(a^5+b^5)CDtK.
\]
Subtract $P^5D^4(a^3+b^3)$ and divide by $t$. Using $P^5=aD-bt$,
$P^5S=(aD)^3-(bt)^3$ and $bCK=D^3+t^3$, the two parts are
\begin{align*}
 b(a^3+b^3)D^4-b^5CDK&=bD P^5S,\\
 a(a^3+b^3)t^4-a^5CDK&=-at P^5S-a^4P^5CK .
\end{align*}
This proves \eqref{relation}. After expanding $S$ and $K$, each
word on the right is polynomial in $P$ in the initial cluster and
hence has zero projection.

Suppose a strongly positive basis exists. Choose a basis element
contributing to $e_{-4}$ in $\pi(A)$. By Lemma~\ref{clear} its
projected support is contained in $\{e_{-4},e_{-1}\}$, and by
Lemma~\ref{vanish} it must contain both monomials. No $\pi(L_j)$
contains both. Thus the chosen basis element occurs in none of
the $L_j$ and in none of the words on the right of \eqref{relation}.
Its coordinate in that identity gives a contradiction. Taking
$\ell=n-3$ proves the result.
\end{proof}

\section{Changing coefficients}\label{change}

A semifield $\PP$ is an abelian multiplicative group with an
associative, commutative addition $\oplus$ over which multiplication
distributes. The ring $k[\PP]$ is its group ring, with ordinary formal
addition. The group is torsion-free. Indeed, if $p^d=1$ for $d>0$,
then multiplication by $p$ fixes $1\oplus p\oplus\cdots\oplus p^{d-1}$,
so $p=1$. Hence the group ring is a domain, as each finitely generated
subgroup is free abelian. For the tropical semifield on a free basis,
$\oplus$ takes the coordinatewise minima of the exponents.

We use normalized coefficients as in \cite[\S2]{FZIV}. For an
initial tuple $y=(y_1,\ldots,y_n)\in\PP^n$ and exchange matrix $B$
write $\A(B,y;\PP)$ for the resulting algebra over $k[\PP]$.
At each seed define $\widehat y_j=y_j\prod_i x_i^{b_{ij}}$.
Mutation at $j$ is given by \eqref{mut} and
\begin{align}
 x'_j&=\frac{1+\widehat y_j}{(1\oplus y_j)x_j}
                  \prod_i x_i^{[-b_{ij}]_+},\label{norm}\\
 y'_j&=y_j^{-1},\qquad
 y'_r=y_r y_j^{[b_{jr}]_+}(1\oplus y_j)^{-b_{jr}}\quad(r\ne j).
 \label{ymut}
\end{align}
In geometric type the initial $y_j$ are monomials whose exponent
columns are the frozen part of $\widetilde B$. Taking minima in
\eqref{norm}--\eqref{ymut} recovers \eqref{ex}--\eqref{mut}.
The hatted quantities obey \eqref{ymut} with ordinary addition
\cite[Proposition 3.9]{FZIV}. Indeed in
$\widehat y'_r=y'_r(x'_j)^{-b_{jr}}\prod_{i\ne j}x_i^{b'_{ir}}$
the factors $1\oplus y_j$ cancel, and the correction to the
$x_i$-exponent is
\[
 [b_{ij}]_+b_{jr}+b_{ij}[-b_{jr}]_+-[-b_{ij}]_+b_{jr}
 = b_{ij}[b_{jr}]_+ .
\]

\subsection{Descent of the basis}
Suppose $\PP$ is embedded as a multiplicative group in a torsion-free
abelian group $G$. Write
$\A_G=k[G]\otimes_{k[\PP]}\A(B,y;\PP)$.
Choosing representatives $g$ for $G/\PP$, including $1$ for $\PP$,
identifies $\A_G$ with
the direct sum of the $g\A(B,y;\PP)$ in the Laurent ring over $k[G]$.
In particular this extension embeds in the ambient field.

\begin{lemma}\label{descent}
The algebra $\A(B,y;\PP)$ has a strongly positive basis if and only
if $\A_G$ has a $k[G]$-basis with structure constants in $k_+[G]$
containing a $G$-multiple of each cluster monomial.
\end{lemma}
\begin{proof}
Extending a basis proves one implication. For the converse let
$\B$ be such a basis of $\A_G$. Its elements have nonnegative Laurent
coefficients by the proof of Lemma~\ref{clear}, since any cluster
monomial is a unit monomial times a basis element. Every basis
element occurs in the expansion of some word, because the words
span $\A_G$. All coefficients of that word are supported in
$\PP$. Taking one monomial of the corresponding nonzero basis
coefficient and using nonnegativity shows that the Laurent
coefficients of the basis element are supported in a single coset
of $\PP$.

Multiply each basis element by a member of $G$ bringing it into
the identity coset. By the direct sum above, the resulting elements
lie in $\A(B,y;\PP)$. For any element of this algebra expand in
the rescaled basis and project to the identity coset. This simply
discards the terms of each coefficient outside $\PP$, so the basis
spans over $k[\PP]$. Independence follows from independence over
$k[G]$. The rescaling multiplies each structure constant by an element
of $G$, and the projection retains its nonnegativity.

Each cluster monomial now differs from a basis element by a factor
in $\PP$. Two cluster monomials differing by such a factor coincide.
Indeed evaluate the initial variables at one in the semifield, using
$\oplus$ for every sum. By \eqref{norm} every cluster variable
evaluates to one. This evaluation respects equalities of
subtraction-free expressions, since clearing denominators gives
an equality of polynomials with coefficients in $\N[\PP]$, which
can be evaluated in $\PP$. The factor must therefore be one.
We can rescale each appropriate basis element to the unique cluster
monomial in its orbit, preserving positivity.
\end{proof}

\subsection{The reduction}
In fact we can compare two coefficient systems by a single lattice.
This is related to the description of changes of coefficients by
row spans in \cite[Corollary 4.5 and Remark 4.8]{Fr}.
For $v\in\Z^n$ put $y^v=\prod_j y_j^{v_j}$.

\begin{proposition}\label{kernel}
For fixed $B$ the existence of a strongly positive basis depends
on the coefficient system only through
\[
 L_y=\{v\in\Z^n\mid Bv=0,\ y^v=1\}.
\]
\end{proposition}
\begin{proof}
Take two systems $(y,\PP)$ and $(y',\PP')$ with $L_y=L_{y'}$.
We embed both groups in a common group $G$. For this construction
write the groups additively, put $V=\PP\otimes_\Z\Q$ and
$V'=\PP'\otimes_\Z\Q$, and denote the induced linear maps from
$\Q^n$ by $Y,Y'$. Set
\[
 G=(V\oplus V')/\{(Yv,-Y'v)\mid v\in\ker_{\Q} B\}.
\]
On $\ker_{\Q} B$ the kernels of the two maps agree, by clearing
denominators and using torsion-freeness. Thus both $V$ and $V'$
embed in $G$. In this space $Bv\mapsto Y'v-Yv$ is well-defined
on the image of $B$. Extend it linearly to $\Q^n$ and denote the
images of the standard basis vectors, in multiplicative notation,
by $g_1,\ldots,g_n$. Then
\[
 y_j\prod_i g_i^{b_{ij}}=y'_j .
\]

Over $k[G]$ substitute $x_i\mapsto g_i x'_i$, where $x'_i$
here denotes the initial variable for the second system. The
hatted quantities agree initially and hence at every corresponding
seed by their mutation rule. Formula \eqref{norm} now shows
inductively that corresponding cluster variables differ by elements
of $G$. In particular the two extended ordinary algebras coincide
under this substitution, and the $G$-orbits of their cluster
monomials agree. Apply Lemma~\ref{descent} to both systems.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\textup{(4)}]
The subgroup $H$ is finitely generated and torsion-free. Equipping
it with tropical addition for any free basis preserves every relation
$y^v=1$. Apply Proposition~\ref{kernel}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\textup{($1'$)}]
If $B\ne0$, skew-symmetrizability forces both off-diagonal entries
of the two-by-two matrix to be nonzero. Thus $\ker B=0$, so Proposition~\ref{kernel} reduces the assertion
to the coefficient-free case. The seed is acyclic and its exchange
polynomials $1+x_1^b,1+x_2^c$ in distinct variables, with
$b=|b_{12}|,c=|b_{21}|$, are coprime. Thus the ordinary and upper
cluster algebras over $\Z$ agree \cite[Corollary 1.19]{BFZ}.

Here is a direct verification of this equality. Let $f$ belong
to the upper algebra. Write it as a Laurent polynomial in $x_2$
over $\Z[x_1^{\pm1}]$. Since it is Laurent also in
$x'_2=(1+x_1^b)/x_2$, the coefficient of $x_2^{-d}$ is divisible by
$(1+x_1^b)^d$ for $d>0$. Thus $f\in\A[x_1^{-1}]$, and by symmetry
$f\in\A[x_2^{-1}]$. The ideal $(x_1,x_2)$ is the unit ideal of $\A$
since $1=x_1x'_1-x_2^c$. Any two positive powers of $x_1,x_2$
also generate the unit ideal, by expanding a sufficiently high power
of this identity. Clearing the two denominators now gives $f\in\A$.

Apply \cite[Theorem 0.3]{GHKK} to the coefficient-free cluster
$\mathcal A$-variety over $\C$. The two exchange covectors are
independent, hence lie in a strictly convex cone. Parts (2), (3)
and (5)--(7) of that theorem give linearly independent theta
functions containing the cluster monomials, with nonnegative
integral multiplication constants and integral Laurent expansions
in every cluster. Each therefore belongs to the integral upper
cluster algebra, hence to the integral ordinary algebra. Conversely
their integral span is closed under multiplication and contains
the generators. This proves the assertion over $\Z$ and, by extension
of scalars, over $\C$.

If $B=0$, each position has two variables $x_j$ and
$c_j/x_j$ where $c_j=(1+y_j)/(1\oplus y_j)\in k_+[\PP]$.
The monomials using at most one of the two variables at each position
span by cancellation of opposite pairs. They have distinct Laurent
exponent vectors and their products reduce with coefficients in
$k_+[\PP]$, giving the desired basis.
\end{proof}

\end{document}